\documentclass[12pt]{article}
\usepackage{amsmath,amssymb,amsfonts,mathtools}
\usepackage[letterpaper,top=2cm,bottom=2cm,left=2.5cm,right=2cm]{geometry}
\usepackage{amsthm}
\usepackage{tikz-cd}
\usepackage[T1]{fontenc}
\usepackage{xcolor}
\usepackage[affil-it]{authblk}
\usepackage[colorlinks=true,allcolors=blue]{hyperref}
\hypersetup{pdftitle={Distributive Laws and the Monad of Logoi},
  pdfauthor={Zhenyu Sun}}
\allowdisplaybreaks[1]

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{definition}[theorem]{Definition}
\numberwithin{equation}{section}
\newcommand{\U}{\mathcal U}
\newcommand{\V}{\mathcal V}
\newcommand{\Spc}{\mathcal S}
\newcommand{\B}{\mathcal B}
\newcommand{\A}{\mathcal A}
\newcommand{\Cat}{\mathsf{Cat}_{\V}}
\newcommand{\Lex}{\mathsf{Lex}}
\newcommand{\Coc}{\mathsf{Coc}}
\newcommand{\Log}{\mathsf{Log}}
\newcommand{\W}{\mathsf W}
\newcommand{\Mnd}{\mathsf{Mnd}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\lex}{\mathrm{lex}}
\newcommand{\cc}{\mathrm{cc}}
\newcommand{\geo}{\mathrm{geo}}
\newcommand{\one}{\mathbf{1}}
\newcommand{\oo}{\infty}
\newcommand{\prsh}{\mathcal P}
\newcommand{\vP}{\prsh_{\V}}
\newcommand{\simeqar}{\xrightarrow{\ \sim\ }}
\newcommand{\emp}{\varnothing}
\newcommand{\barP}{\overline P}
\DeclareMathOperator{\Map}{Map}
\DeclareMathOperator{\Fun}{Fun}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Nat}{Nat}
\DeclareMathOperator{\Alg}{Alg}
\DeclareMathOperator{\Adm}{Adm}
\DeclareMathOperator{\Str}{Str}
\DeclareMathOperator*{\colim}{colim}

\title{Distributive Laws and the Monad of Logoi}
\author{Zhenyu Sun}
\date{}

\begin{document}
\maketitle

\begin{abstract}
A pullback over a colimit can retain paths that disappear if one
evaluates the colimit first. We study this obstruction for the
monads $L$ and $P$ that freely adjoin finite limits and small
colimits to an $\infty$-category. We construct a coherent
distributive law $LP\to PL$ and identify its composite monad with
the one from the free logos adjunction. The space of strong
monoidal realizations of the shuffle category with the two monads fixed
is contractible. We prove this by restricting each operation to
subwords, inserting units in the missing positions. In the reverse direction,
one unit equation already fails at every nonempty category.
For a category with finite limits and small colimits, a composite
action exists precisely when colimit evaluation preserves the
pullbacks of cospans with at least two representable entries.
This test characterizes descent even when mapping spaces are large.
\end{abstract}

\setcounter{tocdepth}{1}
\hypersetup{bookmarksdepth=2}
\tableofcontents
\newpage

\section{The multiplication on the free logos}

Let $G$ be a nontrivial small group. Pull the base point of
$BG$ back along itself in spaces. Taking connected components
before or after this pullback gives different answers. The comparison
\[
       \pi_0(*\times_{BG}*) \longrightarrow *\times_{\pi_0 BG}*
\]
sends the underlying set of $G$ to a singleton. In both spaces and
sets, pullback over a fixed base preserves colimits in each variable.
The difference appears when we evaluate the base as a colimit.
In sets, colimit evaluation on constant space-valued presheaves
is precisely $\pi_0$.

Write $LC$ for the free finite-limit completion of an $\infty$-category
$C$ and $PC$ for its free small-colimit completion. Their units are
$i_C:C\to LC$ and $y_C:C\to PC$. Part~I proves monadicity
and identifies the underlying endofunctor of the free logos monad
with $PL$ \cite[Theorem~1.2 and Proposition~7.1]{First}.
We write $L$ for the functor called $Q$ there and suppress forgetful
functors. To express the multiplication in terms of those of $L$
and $P$, we pass the middle $L$ in $PLPL$ across $P$.
For a pullback,
this step must retain the paths in the base. The map we need is
a left exact functor satisfying
\begin{equation}\label{eq:restriction}
 \lambda_C:LPC\longrightarrow PLC,\qquad \lambda_C i_{PC}\simeq P i_C.
\end{equation}
Once $PLC$ has finite limits, this prescription determines the
functor up to contractible choice. How much does it determine
about all iterated products?

Anel described the free logos, its monadicity and the relation
between descent and distributivity
\cite[slides 66, 71 and 74--75]{Anel}. Reporting on joint work
with Anel, Joyal recalled the left exactness criterion for presentable
$\infty$-categories and proposed an enriched analogue
\cite[pp.~2290--2291]{Joyal}. For a distributive scale of weights
he described the free object, the composite monad and its algebras.
His extension formula gives \eqref{eq:restriction} in our notation,
where the unit along which we extend is the one at $PC$.
The conjecture on distributivity of compact weights concerns
an $\omega$-presentable symmetric monoidal closed base. We work
with spaces and conical finite limits.

In ordinary category theory, Garner and Lack lift free cocompletion
to finitely complete categories and characterize the pseudoalgebras
by left exactness of colimit evaluation
\cite[Propositions~2.3--2.5]{GL}. Marmolejo constructs laws of a co-KZ
doctrine over a KZ doctrine from compatibility data
\cite[Theorem~11.5]{Marm99} and compares pseudoalgebras for
a lifting with those for the composite \cite{Marm}.
Marmolejo and Wood recover transitions from algebra structures
on images of free objects. For a colax-idempotent pseudomonad
over a lax-idempotent one they identify each law with the
canonical one up to coherent isomorphism
\cite[Theorems~6.1 and~7.4]{MW}.
Walker proves essential uniqueness of pseudo-distributive laws
over a Kock--Z\"oberlein pseudomonad
\cite[Theorem~35 and Corollary~49]{Walker}. In the higher setting
Abell\'an and Blom prove monadicity for both completions and
show that $P$ is lax-idempotent and $L$ is oplax-idempotent
\cite[Theorem~9.1 and Examples~9.4 and~9.7]{AB}.

Consider the word $LLPP$. We can multiply like letters first, or
move both copies of $L$ past both copies of $P$ and then multiply.
The four comparisons of Beck \cite{Beck} relate these calculations.
We use Nikoli\'c's shuffle category \cite[Appendix~A.2]{Nikolic}
to index these operations. Replacing any selection of letters by
units gives tests on the image of each shuffle map. We first use
the tests to construct a coherent realization and to identify the
resulting associative algebra with the adjunction monad
(Theorem~\ref{thm:coherence} and Proposition~\ref{prop:monad}).
We then prove that the two Beck comparisons involving the unit and
multiplication of $L$ force the crossing of any realization to be
left exact. This yields the computation of the entire homotopy fibre
over the two monads in Theorem~\ref{thm:unique}.

The first step in the uniqueness argument needs no coherence
hypothesis on the two comparisons. Proposition~\ref{prop:force}
treats $LF\to FL$ for any endofunctor $F$, using just a unit
identification and the existence of a multiplication comparison.
In the reverse direction a countable coproduct already rules out
one unit equation for $P$ and $L$ (Proposition~\ref{prop:reverse}).
Finally we return to the example of $BG$.
Proposition~\ref{prop:two} separates the pullbacks that test
stability under base change from the further ones needed to
detect descent.

\subsection{Conventions}

Fix Grothendieck universes $\U=V_\kappa\in\V=V_\nu$ with
$\omega<\kappa<\nu$ strongly inaccessible. Throughout, a small diagram
is indexed by a simplicial set with fewer than $\kappa$ simplices,
up to equivalence. A finite shape has finitely many nondegenerate
simplices. A category is an $(\infty,1)$-category. It is small
if it admits a model in $\U$. As an indexing shape, a simplicial
set denotes the category it presents. We work in
$\B=\Cat$ with $\V$-small categories as objects. In particular, their
mapping spaces may be too large for $\U$. We use an auxiliary universe
containing $\V$ for $\B$, $\Fun(\B,\B)$ and diagrams indexed by $\B$.
Changing that auxiliary universe never enlarges the allowed class of
colimits. For example $PPC$ is generated by the representables of
$PC$ under the same $\U$-small colimits used to construct $PC$.
Between finitely complete categories, a functor is lex if it
preserves finite limits, equivalently if it preserves terminal
objects and pullbacks.
A cocontinuous functor preserves all small colimits.

Write $\Lex$ and $\Coc$ for the subcategories of $\B$ having the
indicated structures and structure-preserving maps. Write $\Log$ for
the category of \emph{logoi}. An object $E$ has both structures.
For every small diagram $X:K\to E$ with colimit $X_*$, it satisfies
\emph{descent}, meaning that pullback gives an equivalence
\begin{equation}\label{eq:descent}
 E_{/X_*}\longrightarrow\lim_{k\in K^\op} E_{/X_k}.
\end{equation}
Morphisms of logoi preserve both structures. We call
such functors geometric. They have the direction of inverse images.
All three subcategories retain the full components of the mapping
spaces specified by their conditions on functors.

Products of endofunctors are written in order of composition, so the
first letter acts last. Write $\ell:LL\to L$ and $m:PP\to P$ for
the multiplications. A monad is a unital associative algebra in the
monoidal $\infty$-category $\End(\B)=\Fun(\B,\B)$ under composition.
For a monad $T$, $\Alg_T(\B)$ means the category of coherent left
$T$-modules in $\B$ under the evaluation action. Its mapping spaces
are those of the Eilenberg--Moore category. In particular we keep
the coherence data of an action and of an action-preserving map.

We describe a coherent law by a strong monoidal functor out of the
nerve of the walking distributive law. Section~\ref{sec:words} gives
its presentation. The two axes are the full monoidal subcategories
of words in a single letter, including the empty word.
Section~\ref{sec:gray} also constructs a law in the Gray tensor
formulation. The uniqueness assertion below concerns realizations
of the shuffle category.

\begin{theorem}\label{thm:main}
There is a homotopy coherent distributive law
$\lambda:LP\to PL$ with the following properties.
\begin{enumerate}
\item Its crossing is the lex extension in \eqref{eq:restriction}.
The monad $P$ restricts to a monad $\barP$ on $\Lex$.
On the space of strong monoidal functors from the walking law
to $\End(\B)$, restriction to the two axes has contractible
homotopy fibre over $(L,P)$. For nonempty $C$ no functor
$r:PLC\to LPC$ satisfies the reverse unit equation
$r\,y_{LC}\simeq L y_C$.
\item The composite is equivalent as an associative algebra to the
monad of the free logos adjunction. The underlying unit and multiplication
are
\begin{equation}\label{eq:mult}
 \id\xrightarrow{i}L\xrightarrow{yL}PL,\qquad
 PLPL\xrightarrow{P\lambda L}PPLL\xrightarrow{mLL}PLL
                 \xrightarrow{P\ell}PL.
\end{equation}
\item There are equivalences over $\B$
\[
 \Alg_{PL}(\B)\simeq\Log\simeq\Alg_{\barP}(\Lex).
\]
If $C$ has finite limits and small colimits, the space of coherent
$PL$-algebra structures over $C$ is contractible when the colimit
evaluation $e_C:PC\to C$ is lex and empty otherwise. This exactness
condition is equivalent to \eqref{eq:descent}. It suffices to
test cospans in $PC$ with at least two representable entries.
\end{enumerate}
\end{theorem}

\section{Exactness of relative cocompletion}\label{sec:extension}

For a finitely complete $A$, the free logos relative to finite
limits has underlying category $PA$ by
\cite[Proposition~7.1]{First}. Once a limit $Z$ of a diagram
$X$ exists in $PA$, it is pointwise, since
\[
 Z(a)\simeq\Map_{PA}(y_Aa,Z)\simeq\lim_j X_j(a).
\]
Part~II uses this exactness in the proof of
\cite[Lemma~8.1]{Second}. Here we give a direct proof. We compute
one pullback at a time on a small stage, even if no small full
subcategory of $A$ contains the generators in question.

For $C\in\B$ put $\vP(C)=\Fun(C^\op,\Spc_{\V})$. Define $PC$ as the
full subcategory generated by representables under small colimits inside
$\vP(C)$. Define $LC$ as the opposite of the full subcategory generated
by corepresentables under finite colimits in $\Fun(C,\Spc_{\V})$.
Both ambient functor categories have $\V$-small mapping spaces, by
the end formula, although their collections of objects may be larger.
For $PC$, start with the representables. At a successor stage adjoin
one value of every small colimit of the preceding stage, and at a limit
stage take the union. We retain full mapping spaces throughout. By
inaccessibility of $\nu$, fewer than $\nu$ equivalence classes suffice
at each stage through $\kappa$. Every small diagram in the union at
$\kappa$ is present at an earlier stage, up to equivalence, by
regularity of $\kappa$. For finite colimits the corresponding union
can be taken at $\omega$. This gives essentially $\V$-small models.
If $C$ is small then $PC\simeq\Fun(C^\op,\Spc_\U)$ by the category of
elements, and $LC$ is essentially small.

Apply the free completion theorem \cite[Proposition 5.3.6.2]{HTT}
in $\V$ with a $\V$-small set of representatives of $\U$-small shapes, no
prescribed relations, and dually with finite shapes. We obtain, for
$A\in\Lex$ and $D\in\Coc$,
\begin{equation}\label{eq:free}
 \Fun^\lex(LC,A)\simeq\Fun(C,A),\qquad
 \Fun^\cc(PC,D)\simeq\Fun(C,D).
\end{equation}
Here and below superscripts specify full subcategories of functor
categories. Passing to cores gives the free adjunctions and hence
the monads $L$ and $P$. This makes the constructions functorial
independently of the chosen small models. The embeddings $i$ and $y$
are fully faithful. The functor $y_A$ preserves finite limits whenever
$A$ has them, since the ambient limit of the corresponding diagram
of representables is representable. Both $P$ and $L$ preserve fully
faithful functors.
For $P$, left Kan extension along a fully faithful functor is fully
faithful on ambient presheaves, sends representables to representables
and restricts to the relative closures. The same argument on opposites
applies to $L$.

\subsection{Descent and extension from a small category}

A map of diagrams is cartesian if every naturality square is a
pullback. We recall two facts from \cite[Lemmas 2.1 and 3.1]{First}.
The first applies also to the empty diagram.

\begin{lemma}\label{lem:descent}
Let $E$ have finite limits and small colimits. Condition
\eqref{eq:descent} is equivalent to the following test. Given a map
$\bar Y\to\bar X$ of cocones on a small shape $K$, suppose that
$\bar X$ is colimiting and that the map is cartesian on $K$. Then
\[
 \bar Y\ \text{is colimiting}\quad\Longleftrightarrow\quad
 \bar Y\to\bar X\ \text{is cartesian on }K^{\triangleright}.
\]
In particular, in a logos small colimits are stable under base change.
\end{lemma}

\begin{proof}
The target in \eqref{eq:descent} is the category of cartesian families
over $X$. Pullback from $E_{/X_*}$ has a left adjoint there given by
taking colimits of total objects. Indeed, mapping such a colimit to
$Z$ over $X_*$ amounts to mapping the family to $X_k\times_{X_*}Z$
over $X_k$. The forward implication applied to the colimit of a
family asserts invertibility of the unit. The backward implication
applied to pullbacks from the vertex asserts invertibility of the
counit. Conversely these two equivalences imply the test, by
uniqueness of limits and colimits.
\end{proof}

For spaces, descent follows by identifying the slice at a space $S$
with the category of space-valued functors on the groupoid $S$.
The test then gives descent in presheaf categories pointwise. These
statements apply in either universe.

\begin{lemma}[Small source]\label{lem:smallext}
Let $A$ be small and finitely complete. If $E$ is a logos, restriction
induces
\[
 \Fun^\geo(PA,E)\simeq\Fun^\lex(A,E).
\]
The same assertion holds for targets in a larger universe satisfying
the same finite-limit, small-colimit and descent conditions.
\end{lemma}

\begin{proof}
We use the calculation of \cite[Lemma~37]{Mar}, valid for the
geometric universes of \cite[Definition~12]{Mar}. For targets
satisfying the $\infty$-categorical Giraud axioms see also
\cite[Proposition~6.1.5.2]{HTT}. Even in a larger ambient universe
we use the same family of $\U$-small indexing shapes in the free
completion theorem. The inclusion of the smaller universe of spaces
preserves these colimits and identifies the representables on the
small source. The category of elements of each object of
$PA$ remains $\U$-small since $A$ and all presheaf values are
$\U$-small.

The cocontinuous extension $F$ of a lex $f:A\to E$ preserves the
representable terminal object. For a cospan $X\to ya\leftarrow Y$,
present its legs in the slice by the diagrams of representable arrows
$yb_r\to ya$ and $yc_s\to ya$ supplied by the categories of elements.
Base change preserves small colimits in both $PA$ and $E$. Hence
\[
 F(X\times_{ya}Y)\simeq\colim_{r,s} f(b_r\times_a c_s)
                    \simeq FX\times_{f(a)}FY .
\]
Now write $Z=\colim_j ya_j$ and put $X_j=X\times_Z ya_j$ and
$Y_j=Y\times_Z ya_j$. Stability gives $\colim_j X_j\simeq X$.
Each transition square over $ya_j\to ya_k$ is a pullback over a
representable, so its image under $F$ is cartesian. Applying
Lemma~\ref{lem:descent} in $E$ to the resulting colimit cocones
gives $FX_j\simeq FX\times_{FZ}f(a_j)$, and likewise for $Y$.
We can therefore compute the comparison over $Z$ by
\[
\begin{aligned}
 F(X\times_ZY)&\simeq\colim_j F(X_j\times_{ya_j}Y_j)\\
              &\simeq\colim_j\bigl(FX_j\times_{f(a_j)} FY_j\bigr)
               \simeq FX\times_{FZ}FY .
\end{aligned}
\]
All comparisons respect the projections. Since Yoneda is lex,
restriction in \eqref{eq:free} gives the asserted equivalence.
\end{proof}

\subsection{Passing to large sources}

In \cite[proof of Proposition~2.4]{GL} one chooses a small full
subcategory supporting the presheaves under consideration and
closes it under finite limits. If a mapping space between required
objects is too large for $\U$, no such full subcategory exists.
We lift the diagram to a small stage whose map to $A$ need not
be full and adjoin the necessary limits \emph{after} lifting it.

\begin{lemma}\label{lem:pieces}
For any $C\in\B$, every small diagram in $PC$ comes, up to equivalence,
from $PD$ for some small category $D$ equipped with a functor $D\to C$.
\end{lemma}

\begin{proof}
Choose a quasicategory model for $C$. Use the poset of sub-simplicial
sets of cardinality $<\kappa$ that are quasicategories. This poset
is $\V$-small and $\kappa$-filtered. Given fewer than $\kappa$ of
these subsets, take their union and adjoin in $C$ a filler for each
inner horn, iterating countably many times. The result still has
cardinality $<\kappa$. This procedure also puts every simplex in
some such $D$. The inclusions $D\to C$ need not be fully faithful.
This is important when a pair of objects has a large mapping space.
The union presents the filtered colimit in $\B$, as filtered colimits of quasicategories
are computed on the underlying simplicial sets. One may see the latter
fact by taking the complete Segal nerve. Each degree is the core of a
functor category on a finite ordinal, which commutes with filtered
unions since equivalences have finite witnesses. Such unions of
Kan complexes compute colimits in spaces. The degreewise colimit
is already a complete Segal space, being the nerve of $C$.

Apply the left adjoint $\B\to\Coc$ in \eqref{eq:free}. The inclusion
$\Coc\to\B$ preserves $\kappa$-filtered colimits by
\cite[Proposition 5.5.7.11]{HTT}, applied in $\V$ to the categories
with $\kappa$-small colimits in the sense of that result. Consequently
$PC\simeq\colim_D PD$ in $\B$. A small diagram factors up to
equivalence at a stage because its indexing simplicial set presents
a $\kappa$-compact object of $\B$ by
\cite[Proposition 5.4.1.2, (4)--(5)]{HTT}.
\end{proof}

\begin{proposition}[Relative exactness]\label{prop:large}
If $A$ is finitely complete, then $PA$ is closed under finite limits
in $\vP(A)$ and is a logos. For every logos $E$ there is an equivalence
\begin{equation}\label{eq:geom}
 \Fun^\geo(PA,E)\simeq\Fun^\lex(A,E).
\end{equation}
\end{proposition}

\begin{proof}
The terminal object is representable. For a cospan in $PA$ take a
stage $D\to A$ as in Lemma~\ref{lem:pieces}. Factor this functor
through the essentially small finite-limit completion
\[
 D\xrightarrow{i_D}LD\xrightarrow{j} A
\]
with $j$ lex. The functor $P(LD)\to\vP(A)$ extending $y_Aj$ by
small colimits is lex by Lemma~\ref{lem:smallext}. It lands in $PA$
and agrees there with $Pj$. Apply $P i_D$ to the cospan in $PD$.
The image under $Pj$ of its pullback in $P(LD)$ computes the ambient
pullback of the original cospan. This uses preservation by the
composite into $\vP(A)$ and fullness of $PA$ there. It requires
no reflection of limits by $Pj$. We can now apply Lemma~\ref{lem:descent}
in $\vP(A)$, since the inclusion of $PA$ computes both pullbacks
and small colimits.

Now let $F:PA\to E$ extend a lex $f:A\to E$ by small colimits.
For every factorization as above $F Pj$ extends $fj$ and hence is
lex by the small-source lemma. Since $Pj$ computes the pullback of
the lifted cospan, $F$ preserves the original pullback. It preserves
the representable terminal object as well. Thus \eqref{eq:free}
identifies the full subcategories in \eqref{eq:geom}.
\end{proof}

\begin{corollary}\label{cor:lift}
The functor $P$ takes lex maps between finitely complete categories
to geometric maps. Its unit and multiplication at any finitely
complete category are lex. In particular, $P$ lifts coherently to
$\Lex$. The free logos on $C$ is $PLC$ with unit $y_{LC}i_C$.
\end{corollary}

\begin{proof}
If $f:A\to A'$ is lex, $Pf$ is the extension of $y_{A'}f$.
The multiplication $m_A$ is the extension of $\id_{PA}$.
Apply Proposition~\ref{prop:large} to both. For the statement about
the entire monad, consider the monoidal subcategory of $\End(\B)$
whose objects take $\Lex$ to $\Lex$, and whose morphisms have lex
components at objects of $\Lex$. Composition and horizontal composition
preserve these conditions. Its mapping spaces are unions of components.
All operations of the associative algebra $P$ lie in this subcategory,
since any arity is obtained up to equivalence from the unit, the
binary operation and identities. In the monoidal nerve the conditions
on a simplex are detected on its edges, so the associative algebra
restricts with all its coherences. Applying restriction to $\Lex$
gives $\barP$. Finally
\begin{equation}\label{eq:freelog}
 \Fun^\geo(PLC,E)\simeq\Fun^\lex(LC,E)\simeq\Fun(C,E)
\end{equation}
by \eqref{eq:geom} and \eqref{eq:free}.
\end{proof}

\subsection{The free logos in the syntax of Part~II}

There is also a syntactic description of the free object. Take
a quasicategory presenting $C$ and form its horizontal array
$\mathsf h(C)$ of Part~II. In horizontal degree $n$ it is constant
vertically with value $C_n$, and it has no marked cones or cocones. Its underlying complete Segal replacement presents
$C$ \cite[Theorem~4.11]{JT}. A model of this array in $E$ is thus
an arbitrary functor $C\to E$. By \cite[Proposition~4.4 and
Theorem~5.1]{Second} and \eqref{eq:freelog}, restriction to generators
gives natural equivalences
\[
 \Fun^\geo\bigl(\operatorname{Syn}(\mathsf h(C)),E\bigr)
 \simeq\Fun(C,E)\simeq\Fun^\geo(PLC,E).
\]
Taking cores and applying Yoneda identifies
$\operatorname{Syn}(\mathsf h(C))\simeq PLC$ under $C$, up to
contractible choice. In particular, a functor $C\to PLD$ extends to
a geometric functor $PLC\to PLD$. Under this identification,
strict substitution on the chosen free arrays
\cite[Theorem~3.2]{Second} presents composition
of the geometric extensions \cite[Corollary~5.2]{Second}.
The construction of the monad multiplication below uses the
universal property \eqref{eq:freelog} directly.

\section{The crossing and the Beck comparisons}\label{sec:crossing}

Let $a_A:LA\to A$ denote evaluation of formal finite limits when
$A\in\Lex$. Write $e_D:PD\to D$ for evaluation of small colimits
when $D\in\Coc$. Thus $\ell_C=a_{LC}$ and $m_C=e_{PC}$.
The crossing is given by
\begin{equation}\label{eq:lambda}
 \lambda_C=a_{PLC}\circ L(P i_C):LPC\longrightarrow PLC.
\end{equation}
By Corollary~\ref{cor:lift}, $PL$ takes values in $\Lex$ and the
counit $a$ is natural there. Thus \eqref{eq:lambda} is the mate of
$P i$ under the free lex adjunction on diagrams indexed by $\B$.
The space of natural lex extensions with the identification
\eqref{eq:restriction} is contractible.

\begin{lemma}[Beck comparisons]\label{lem:beck}
The crossing satisfies four natural equivalences.
\begin{equation}\label{eq:four}
\begin{aligned}
 \lambda\circ iP &\simeq P i, &
 \lambda\circ Ly &\simeq yL,\\
 \lambda\circ\ell P &\simeq P\ell\circ\lambda L\circ L\lambda, &
 \lambda\circ Lm &\simeq mL\circ P\lambda\circ\lambda P .
\end{aligned}
\end{equation}
\end{lemma}

\begin{proof}
The first comparison is the restriction defining the mate. In each
remaining pair both maps are lex. For the last pair this uses
Corollary~\ref{cor:lift} for $P\lambda_C$ and $m_{LC}$.
In the second comparison restrict along $i_C$. The two maps become
$P i_C\, y_C$ and $y_{LC}i_C$, identified by naturality of $y$.
For the third restrict along $i_{LPC}$. The left side gives $\lambda_C$,
and the right side reduces to
$P\ell_C\,P i_{LC}\,\lambda_C\simeq\lambda_C$.
For the fourth restrict along $i_{PPC}$. The right side becomes
\[
 m_{LC}\,P\lambda_C\,P i_{PC}
 \simeq m_{LC}\,PP i_C\simeq P i_C\,m_C,
\]
which is the restriction of the left side. In each case
\eqref{eq:free} lifts the comparison. The adjunctions also hold on
functor categories with any fixed parameter, so these arguments apply
to natural transformations.
\end{proof}

\subsection{Computing the crossing}

To compute the value at $z\in LC$ of a presheaf $P i_C(F)$, with $F\in PC$, put
\[
 G_z(F)=\int^{c\in C} F(c)\times\Map_{LC}(z,i_Cc).
\]
The coend is taken in $\Spc_{\V}$. By the pointwise Kan extension
formula, $G_z(F)\simeq(P i_C F)(z)$.
An object $u\in LPC$ corresponds to an iterated finite colimit of
corepresentables, denoted $U_u:PC\to\Spc_{\V}$.
Then
\begin{equation}\label{eq:point}
 \lambda_C(u)(z)\simeq\Map_{\Fun(PC,\Spc_{\V})}(U_u,G_z).
\end{equation}
Both sides are lex in $u$. For the left side this follows from
Proposition~\ref{prop:large}. On corepresentables the equivalence is
given by Yoneda. Free extension, with $z$ as parameter, identifies
the two sides and shows that the right side defines an object of
$PLC$ even when $C$ is large.

For example, let $X=\colim_r y_C b_r$ and $Y=\colim_s y_C c_s$
map to $y_Cd$ by small diagrams over $d$. Then
\begin{equation}\label{eq:special}
 \lambda_C\bigl(i_{PC}X\times_{i_{PC}y_Cd}i_{PC}Y\bigr)
 \simeq
 \colim_{r,s}y_{LC}\bigl(i_Cb_r\times_{i_Cd}i_Cc_s\bigr).
\end{equation}
Indeed, $P i_C$ is cocontinuous, $y_{LC}$ is lex, and base change in
$PLC$ preserves small colimits. For an arbitrary base $Z$ the value
at $z$ is $G_z(X)\times_{G_z(Z)}G_z(Y)$. This last pullback of spaces
includes the paths identifying the images in $G_z(Z)$.

\begin{remark}\label{rem:noninv}
The law is directed. At $C=\emp$ one has $P\emp\simeq L\emp\simeq\one$
and $PL\emp\simeq\Spc_\U$. The generator $x$ of $L\one$ goes to the
empty space since $P i_{\emp}$ preserves initial objects. The empty
space and the point are closed under finite limits up to equivalence,
so the image consists of subterminal spaces. In particular
$x\times x\to x$ becomes an equivalence. In $L\one$ this projection
cannot be invertible, since lex evaluation at a two-point space
sends it to the projection from four points to two.
\end{remark}

\begin{proposition}[The reverse unit]\label{prop:reverse}
For a nonempty category $C$ there is no functor $r:PLC\to LPC$ with
\[
                         r\,y_{LC}\simeq L y_C .
\]
For $C=\emp$ there is a functor satisfying both this condition and
$r\,P i_C\simeq i_{PC}$.
\end{proposition}

\begin{proof}
Write $\one$ for the terminal category. Choose $c:\one\to C$ and write $!:PC\to\one$ for the unique functor.
If $r$ existed, the composite
\[
 b: P(L\one)\xrightarrow{P(Lc)}PLC\xrightarrow{r}LPC
                                   \xrightarrow{L(!)}L\one
\]
would satisfy $b\,y_{L\one}\simeq\id_{L\one}$ by naturality of $y$.
We show that even this retraction is impossible.

Write $L\one=\mathcal D^\op$, where $\mathcal D$ is the closure
of the point under finite colimits in spaces. Every object of
$\mathcal D$ has finitely many components, since $\pi_0$ preserves
colimits. Let $x,d\in L\one$ correspond to the point and the
two-point space. In $P(L\one)$ take the countable coproduct of
copies of $y_{L\one}d$. Applying $b$ to its injections gives arrows
$u_n:d\to q$ to a common object. For each sequence of maps
$f_n:d\to x$, the maps $y_{L\one}f_n$ induce a map out of the
coproduct. Applying $b$ and using the retraction gives a map
$q\to x$ whose restrictions along the $u_n$ are the $f_n$ up to
homotopy. Hence
\[
 \pi_0\Map_{L\one}(q,x)\longrightarrow
       \prod_{n\in\mathbb N}\pi_0\Map_{L\one}(d,x)
\]
is surjective. The source is the finite set of components of the
space corresponding to $q$, whereas the target is the set of all
binary sequences. This contradiction uses no preservation property
of $b$.

For $C=\emp$ we seek a functor $\Spc_\U\to L\one$.
Send the empty space to $x$ and every nonempty space to the terminal
object of $L\one$. This factors through the ordered set
$\{0<1\}$ by taking support. The two units pick out the point and
the empty space respectively, so both restrictions hold.
\end{proof}

\section{Coherence for words in two letters}\label{sec:words}

Return to $LLPP$. Every way of moving the two $P$'s to the left
and multiplying like letters gives the same function from the four
input positions to the two output positions of $PL$. In a longer
word a function can remember much more, including which output
positions were inserted by units. We first identify the possible
functions and then determine a space of realizations for each.

\subsection{The walking law}

Let $\W$ be the following strict monoidal category. Its objects are
finite words in $L,P$, including the empty word $1$. A map
$f:w\to v$ is a colour-preserving function on the positions of the
two words with these order conditions.
\begin{enumerate}
\item On the positions of either one colour, $f$ is weakly increasing.
\item If a $P$ precedes an $L$ in $w$, their images occur in that
strict order in $v$.
\end{enumerate}
Composition is composition of functions. Tensor product is concatenation,
using ordered sum on maps. A word also denotes its ordered set of
positions when we speak of subsets or images.

We identify $\W$ with the monoidal category of shuffles in
\cite[Appendices~A.1--A.2]{Nikolic}. For a word $w$ let $r(t)$ and
$s(t)$ count the letters $L$ and $P$, respectively, in its first
$t$ positions, including $t=0$. The pair $(r,s)$ specifies a shuffle
since exactly one count increases by one at each step. Write
$(\bar r,\bar s)$ for the corresponding pair for $v$.
Under interval duality a function satisfying the first condition
gives two monotone endpoint-preserving maps $\xi,\rho$.
Here $\xi(i)$ counts source letters mapped to the first $i$ copies
of $L$ in $v$, and $\rho(j)$ counts those mapped to the first $j$
copies of $P$. Conversely, their successive increments give the
sizes of the ordered fibres and hence determine the function.

For each prefix of $v$ of length $k$, the shuffle inequality of
\cite[(98), (194) and (201)]{Nikolic} reads
\[
 \min\{t\mid r(t)\ge \xi(\bar r(k))\}
 \ \le\
 \max\{t\mid s(t)\le \rho(\bar s(k))\}.
\]
The left side is the last position of an $L$ mapped into the prefix,
or zero if there is none. The right side is the position just before
the first $P$ mapped outside the prefix, or $|w|$ if there is none.
Thus the inequality fails precisely when a $P$ mapped outside
precedes an $L$ mapped inside. Any violation of the second order
condition is detected by ending the prefix at the image of that $L$.
The correspondence respects composition by taking successive inverse
images of prefixes. It respects tensor product by concatenating the
counting paths. We give a normal form in these coordinates.

\begin{lemma}[Presentation]\label{lem:walking}
The category $\W$ is generated under composition and tensor by two
units, two binary multiplications, and the crossing $LP\to PL$.
A presentation is given by the two monoid structures and the four
Beck equations \eqref{eq:four}, read as equalities of formal arrows.
\end{lemma}

\begin{proof}
Sort the letters by their target positions under $f$, retaining
the source order within each fibre. Each adjacent inversion has the form $LP$ and can
be exchanged. After sorting, multiply the letters of each fibre into
one output, using a unit for an empty fibre. This gives the map $f$.
The sorting composite is independent of the exchanges chosen. Two possible first
exchanges are disjoint, hence commute by interchange, and after both
exchanges the inversion number is smaller. Induction proves the claim.

To see that this gives a normal form modulo the stated relations,
postcompose a sorted expression by a generator tensored with identities.
A unit inserts an empty fibre. Multiplication joins two adjacent fibres
of one colour, whose combined order was already the source order by
monotonicity. The monoid equations give the new fibre operation.
A crossing after the two fibre operations of arities $r,s$ can be
pushed before them by the two multiplication equations, inductively
on $r+s$, using the unit equations if $r$ or $s$ is zero. It crosses
the entire $L$-block past the $P$-block. These are precisely the new
inversions, since the order conditions on $f$ forbid any of those
$P$'s from originally preceding any of those $L$'s. This is the
sorting operation for the new function. Every tensor of expressions
is a composite of such single steps, proving the presentation.
\end{proof}

A \emph{coherent realization} of the law is a strong monoidal
$\infty$-functor
\begin{equation}\label{eq:monfun}
 N\W\longrightarrow \End(\B)
\end{equation}
carrying the two monoids to the specified monads. Here $N$ takes the
ordinary nerve with its monoidal structure. In particular, an equality
of formal composites is realized coherently with all chains of
factorizations. We construct \eqref{eq:monfun} directly.

We fix a model in which tensoring endofunctors means composing them
literally. Choose a quasicategory for $\B$. The exponential $\B^\B$
has strictly associative and unital composition of simplicial maps.
Write $S=N(\Delta^\op)$ and take $E=\End(\B)^\otimes\to S$ to be the
relative nerve of the diagram $[n]\mapsto(\B^\B)^n$ with block
composition as transition maps \cite[Proposition~3.2.5.21]{HTT}.
This gives fixed cocartesian transports for tensor products. Each
monad still carries its own coherent associative algebra structure.

For an ordinary strict monoidal category $T$, put
$\mathcal F(T)=\Fun^\otimes(NT,\End(\B))^\simeq$, the space of
strong monoidal functors. We use the nonsymmetric monoidal envelope
property \cite[Corollary~A.1.4]{GH} in two cases.
\begin{itemize}
\item The envelope of the unital associative operad is the category
of finite ordinals, including the empty ordinal, and monotone maps,
with ordinal sum. A map specifies one operation for each ordered
fibre. Thus $\mathcal F(\W_A)$ is the space of associative algebras
for either pure subcategory $\W_A$ of words in $A=L$ or $P$.
For the comparison of the associative and $A_\infty$ descriptions
see \cite[Proposition~4.1.3.19]{HA}.
\item For a set of colours with only identity unary operations the
envelope is the discrete monoidal category of words. Write $R$ for
this category on $L,P$, and $R_A$ for its restriction to one
colour. Evaluation on the letters gives
\[
 \mathcal F(R)\simeq(\End(\B)^\simeq)^2,\qquad
 \mathcal F(R_A)\simeq\End(\B)^\simeq .
\]
\end{itemize}
The first description lets us prescribe the monads on both axes.
The second lets us do so while keeping tensor transports fixed.

\subsection{Restrictions along units}

Write $E_w$ for the evaluated endofunctor of a word, with $E_1=\id$.
If $I$ is a subset of positions, let $w_I$ be the subword in the
original order and put
\[
 j_I^w:E_{w_I}\longrightarrow E_w
\]
for the horizontal product of identities in retained positions and
units in missing positions. Iterating such insertions agrees with the
single insertion for the composite inclusion by functoriality of
tensor. Each component of $j_I^w$ is fully faithful by the
observations after \eqref{eq:free}.

The space $\Nat(F,G)$ here means the mapping space in
$\End(\B)$. Its points have functors as components, and its paths
are equivalences of transformations. Postcomposition with an
objectwise fully faithful $j:G\to H$ embeds $\Nat(F,G)$ as a union
of components of $\Nat(F,H)$. Indeed, in the end formula for natural
transformations, the comparison at an arrow $x\to z$ of $\B$ is
\[
 \Fun(Fx,Gz)^\simeq\longrightarrow\Fun(Fx,Hz)^\simeq ,
\]
where the superscript denotes the maximal subgroupoid. This is
$(-1)$-truncated since $Gz\to Hz$ is fully faithful. Limits of such
maps of spaces are again $(-1)$-truncated. In particular a
factorization through $j$, with its comparison, has contractible
space of choices whenever one exists.

Consider a formal arrow $f:w\to v$. If we retain only the inputs
in $I$, its outputs outside $f(I)$ must come from units. The first
retained input also tells us which universal property to use.

\begin{definition}\label{def:adm}
For $f:w\to v$ let $\Adm(f)\subseteq\Nat(E_w,E_v)$ consist of
transformations $T$ satisfying the following condition for every
$I\subseteq w$. There is a factorization
\begin{equation}\label{eq:support}
 T j_I^w\simeq j_{f(I)}^v T_I,\qquad
 T_I:E_{w_I}\longrightarrow E_{v_{f(I)}}.
\end{equation}
When $w_I$ starts with $L$, the components of $T_I$ must be lex.
When it starts with $P$, they must be cocontinuous.
For $I=\emp$ we require $T_I\simeq\id_{\id_{\B}}$. Call such $T$ admissible.
\end{definition}

Admissibility here refers to a transformation over a word map.
Walker uses admissibility of a morphism relative to a
Kock--Z\"oberlein doctrine \cite{Walker}.

For the crossing $LP\to PL$, the full subset requires $\lambda$
to be lex. On a singleton the induced endomorphism of the retained
letter preserves the corresponding operations. By the empty test
and full faithfulness of the output insertion, it restricts along
the unit of that letter to the unit itself. Hence it is equivalent
to the identity by \eqref{eq:free} with parameters. Retaining only
$L$ or only $P$ therefore gives, respectively,
\[
 \lambda\circ Ly\simeq yL,\qquad \lambda\circ iP\simeq P i ,
\]
as in Lemma~\ref{lem:beck}. The empty subset gives
$\lambda\circ iP\circ y\simeq yL\circ i$. These are factorizations
as in \eqref{eq:support}. Preservation is required of $T_I$ before
the missing outputs are inserted.

By full faithfulness the factorizations, when they exist, are unique
up to contractible choice. Thus admissibility selects a union of
components.

To check that the target supports the required limits or colimits,
observe that for a surjection of words
a first $P$ must map to the first position, by both order conditions.
If the source starts with $L$, its target contains $L$. Every word
containing $L$ evaluates to finitely complete categories, by reading
from the last $L$ towards the left and applying
Proposition~\ref{prop:large}. If it also starts with $P$, its values
are logoi. These assertions apply to the surjection
$w_I\to v_{f(I)}$ for every $I$.

Two immediate consequences of full faithfulness will be useful.
First, every $T_I$ is admissible for that induced surjection, by
testing further subsets and cancelling $j_{f(I)}^v$. Second,
if $f$ factors as the surjection $f':w\to v_{f(w)}$ followed by
the inclusion of its image, then
\begin{equation}\label{eq:image}
 (j_{f(w)}^v)_*:\Adm(f')\simeqar\Adm(f).
\end{equation}
Indeed, the test on all of $w$ supplies the factorization and the
other tests are precisely those for $f'$ after cancellation.

\begin{lemma}[Extra exactness]\label{lem:extra}
If $f:w\to v$ is surjective and $w$ contains $L$, every
$T\in\Adm(f)$ is objectwise lex.
\end{lemma}

\begin{proof}
Induct on the number of initial $P$'s before the first $L$.
If this number is zero take $I=w$ in the definition.
Otherwise write $w=Pw'$ and $v=Pv'$. The first position maps to the
first. After removing it from the source, the image is either all
of $v$ or the suffix $v'$, since no other position can be lost.
By induction the map on that image is lex. In the second case
the insertion into $v$ is the outer Yoneda embedding
$y_{E_{v'}}$, which is lex because $v'$ contains $L$.
Consequently the restriction $T\circ y_{E_{w'}}$ is lex.
The transformation $T$ is objectwise cocontinuous with logos target,
so \eqref{eq:geom} makes it lex.
\end{proof}

Here the missing letter, if any, is an outer $P$.
An arbitrary insertion of an $L$-unit need not preserve existing
finite limits. For example, $i_{\one}$ takes the terminal object to the
generator of $L\one$, which admits a lex evaluation at the empty space.

\begin{lemma}[Substitution]\label{lem:subst}
Admissible transformations are closed under composition and tensor
product, over the corresponding operations in $\W$. Every formal
arrow has an admissible realization.
\end{lemma}

\begin{proof}
Let $T\in\Adm(f)$ and $S\in\Adm(g)$ for
$w\xrightarrow{f}v\xrightarrow{g}t$. On a subset $I$ we have
\[
 S T j_I^w\simeq S j_{f(I)}^v T_I
             \simeq j_{g(f(I))}^t S_{f(I)}T_I .
\]
Both factors are on the indicated images, so only surjections need
to be considered. A first $P$ at the source implies a first $P$ in
the intermediate word. Both maps preserve colimits. A first $L$
implies an $L$ somewhere in the intermediate word. The first map
is lex by definition and the second by Lemma~\ref{lem:extra}.
The empty subset gives the identity.

It suffices for tensor products to check whiskering by identity
words. For right whiskering by $b$, retain subsets $I$ of $w$ and
$J$ of $b$. Naturality moves the insertion in $b$ past $T$, leaving
$T_I E_{b_J}$ on the image. If $I$ is empty this is the identity
up to equivalence. For left whiskering by $b$ the map on the image
is $E_{b_J} T_I$, by naturality of the insertion in $b$. If $J$ is
nonempty its first letter gives the required preservation property
since $L$ sends every functor to a lex functor and $P$ sends every
functor to a cocontinuous one. If $J$ is empty the test is the one
for $T_I$.

Identity arrows and units pass the tests by the definition of
insertion. For either multiplication, the full subset gives the
free evaluation, singletons give the identities by the unit laws,
and the empty subset gives the unit, with identity on the empty image. For $\lambda$ we verified the
tests after Definition~\ref{def:adm}. Now apply Lemma~\ref{lem:walking}.
\end{proof}

\begin{proposition}[Contractibility]\label{prop:contract}
For every arrow $f$ of $\W$, the space $\Adm(f)$ is contractible.
\end{proposition}

\begin{proof}
We will remove the first letter by free extension. The tests on
subsets that omit this letter then suffice, because the remaining
tests select whole components and we already have a point.

Induct on the length of the source. By \eqref{eq:image} assume
$f$ is surjective. For empty source the reduced assertion concerns
the identity component in $\Nat(\id_\B,\id_\B)$. In fact the whole
space is contractible. The inclusion $d:\Delta\to\B$ of nonempty finite
ordinals is dense by the fully faithful complete Segal nerve
\cite[Proposition~4.10 and Theorem~4.11]{JT}. Indeed, the category
of elements of the space-valued nerve
$[n]\mapsto\Map_\B([n],C)$ is $\V$-small. Over it take the diagram
that sends $([n],\sigma)$ to $[n]$. Mapping its colimit in $\B$
into $D$ gives the space of maps between the nerves of $C$ and $D$,
hence $\Map_\B(C,D)$. Thus $\id_\B$ is the left Kan extension of $d$
along itself, and $\Nat(\id_\B,\id_\B)\simeq\Nat(d,d)$.
Mapping spaces between ordinals are discrete. Any natural
endomorphism fixes all vertices by the maps $[0]\to[n]$, hence is
the identity.

Write $w=Aw'$ for a single initial letter $A$. Let $\mathcal T$
be the space of transformations $E_w\to E_v$ whose components
are lex for $A=L$ and cocontinuous for $A=P$. Since $E_v$ carries the corresponding structure
functorially, restriction along the first unit gives an equivalence
\begin{equation}\label{eq:strip}
 \mathcal T\simeqar\Nat(E_{w'},E_v).
\end{equation}
To see the functoriality just used, in the colimit case $v$ starts
with $P$. In the limit case $v$ contains $L$, so all the functors
it induces are lex by Corollary~\ref{cor:lift}. The equivalence now
follows by the adjunction \eqref{eq:free} on diagrams indexed by
$\B$. The subspace of objectwise structure-preserving transformations
is exactly the mapping space for these diagrams in $\Lex$ or $\Coc$,
since these subcategories retain entire components.

Let $f_0:w'\to v$ be the restriction of $f$, keeping the full
target. It need not be surjective, which is why the reduction
\eqref{eq:image} is made at every length. The tests for subsets
omitting the first position say
exactly that the image in \eqref{eq:strip} lies in $\Adm(f_0)$.
Their inverse image is the pullback
\[
 \mathcal T\times_{\Nat(E_{w'},E_v)}\Adm(f_0).
\]
Since $\Adm(f_0)$ is a union of components, this computes the
homotopy pullback. It is contractible by induction and
\eqref{eq:strip}. The other tests
select a union of its components and Lemma~\ref{lem:subst} gives
a point in that union. Therefore the union is the entire space.
\end{proof}

\subsection{Fixing the tensor products}

Write $D=(N\W)^\otimes$ for the nerve of the ordinary category of
operators of $\W$. It contains $R^\otimes$, the operators on the
same words with identity block maps, and $D_A=(N\W_A)^\otimes$ for
$A=L,P$. The evaluation $w\mapsto E_w$ gives a map
$r:R^\otimes\to E$ over $S$ by the fixed tensor transports.
We will require our functor to agree with $r$ on this subcomplex.
We explain why this can be done even for a monad specified in advance.

For any inclusion $K\subseteq H$ of simplicial sets over $S$,
restriction gives a Kan fibration
\begin{equation}\label{eq:resfib}
 \Fun_{/S}(H,E)^\simeq \longrightarrow \Fun_{/S}(K,E)^\simeq.
\end{equation}
Indeed, $E\to S$ is a categorical fibration since it is cocartesian.
By the cartesian Joyal model structure, the map
\[
 \Fun(H,E)\longrightarrow
 \Fun(K,E)\times_{\Fun(K,S)}\Fun(H,S)
\]
is a categorical fibration. Pull back at the structure map $H\to S$
and take cores \cite[Theorem~1.9 and Proposition~1.16]{JT}.
The condition of carrying specified edges to cocartesian edges is
invariant under equivalence, so one may restrict to the corresponding
unions of components.

For example, let a monad be given with an identification of its
underlying object with $A$. Realize it on $\W_A$ by the envelope
property. On $R_A$ its restriction can be joined to the prescribed
tensor powers by a path inducing the given identification on the
generator. This follows from the equivalence
$\mathcal F(R_A)\simeq\End(\B)^\simeq$. Lift the path along restriction
from $D_A$ to $R_A^\otimes$ using \eqref{eq:resfib}. The resulting
functor agrees literally with the prescribed transports. Its operations
on $A$ agree up to homotopy with the original ones transported by
the specified identification, since the tensor comparisons determine
the equivalences on every power. In particular, when $A$ is already
fixed we use the identity on the generator. We call such a functor
normalized.

\subsection{Extending the operations}

Every operator factors as the cocartesian transport for its blocks
followed by a tuple of word maps in one fibre. For a normalized
functor, the inert projections to individual entries recover the
images of these word maps. Applying the active map that tensors the
entries, first to the source and then to the target of a tuple, gives
a square commuting up to homotopy. Both composites lie over the
same base arrow, since $S$ has discrete mapping spaces. Precomposition
with the fixed cocartesian transport at the source identifies maps
in the target fibre with maps over that arrow, also for the empty
tensor. Thus the image of a tensor of
word maps is the tensor of their images. In particular we can check
admissibility on the generators in Lemma~\ref{lem:walking} and use
Lemma~\ref{lem:subst} for every block of every operator.

\begin{theorem}\label{thm:coherence}
There exists a strong monoidal realization \eqref{eq:monfun}
whose operations are admissible. It restricts to $L,P$ as coherent
monads, and its crossing is equivalent to \eqref{eq:lambda}.
\end{theorem}

\begin{proof}
Inside $D\times_S E$ keep, over $[n]$, the vertices

\[
 ((w_1,\ldots,w_n),(E_{w_1},\ldots,E_{w_n})).
\]
An arrow of $D$ over the opposite of $\alpha:[m]\to[n]$ consists
of $m$ formal arrows
\[
 f_j:w_{\alpha(j-1)+1}\cdots w_{\alpha(j)}
       \longrightarrow v_j,\qquad 1\le j\le m .
\]
An empty block gives the empty word. Inputs outside the indicated
blocks are discarded. Use the fixed tensor transport in $E$ to
identify each component of the second arrow with a transformation
from the evaluation of that block to $E_{v_j}$. Require it to
belong to $\Adm(f_j)$.

Retain every simplex with these vertices and edges. The result
$\A^\otimes$ is a subcategory. Indeed, the arrow tests select
components of mapping spaces. Composition replaces each block map
by a composite with a tensor of block maps, so
Lemma~\ref{lem:subst} proves closure under composition. Equivalently,
in an inner horn of dimension two the missing edge of any filler
passes the test, and in higher dimensions all edges were present.

Consider the projection $\pi:\A^\otimes\to D$. Since $E\to S$ is
a categorical fibration, $D\times_S E$ computes the homotopy
pullback. The mapping spaces of $D$ and $S$ are discrete. Thus over
a fixed arrow of $D$ the mapping space in the pullback is equivalent
to the space of arrows of $E$ over $\alpha^\op$ with the given
endpoints. Factoring through the chosen cocartesian transport
identifies this space with a mapping space in the product fibre
over $[m]$. The retained components give a natural equivalence
\[
 \operatorname{fib}_{(\alpha^\op,(f_j))}\!
 \left(\Map_{\A^\otimes}(\widetilde w,\widetilde v)
             \longrightarrow\Map_D(\mathbf w,\mathbf v)\right)
 \simeq\prod_{j=1}^m\Adm(f_j),
\]
where $\widetilde w,\widetilde v$ are the chosen vertices over the
tuples $\mathbf w,\mathbf v$. By Proposition~\ref{prop:contract}
this space is contractible, including when $m=0$. Thus $\pi$ is
fully faithful and bijective on vertices.

In fact $\pi$ is a trivial categorical fibration. For an inner horn
lift, fill in $\A^\otimes$. The projection of the filler is the
prescribed simplex because a simplex of an ordinary nerve is determined
by its spine. Equivalences in $D$ are identities, since this holds
in $\Delta^\op$ and an isomorphism of words must preserve the order
of every pair of letters by applying the two order conditions in both
directions. Hence equivalences lift, which proves the categorical
fibration assertion \cite[Corollary 2.4.6.5]{HTT}. Together with the
equivalence just proved this gives the right lifting property against
all monomorphisms.

For any simplicial subset $K\subseteq D$, a section on $K$ therefore
extends over $D$ in a contractible space of ways. Indeed, the lifting
problems for boundaries of parameter simplices reduce to lifting
against
\begin{equation}\label{eq:relative}
 (D\times\partial\Delta^q)
 \mathop{\cup}_{K\times\partial\Delta^q}
 (K\times\Delta^q)\ \hookrightarrow\ D\times\Delta^q.
\end{equation}

Take $K=R^\otimes\cup D_L\cup D_P$. On $R^\otimes$ use $r$, and on
$D_L,D_P$ use the two normalized monads. These prescriptions agree
on the intersections, including tuples of empty words. They give a
section on $K$ since the two units and multiplications are admissible.
We may also prescribe the single edge $LP\to PL$ by
\eqref{eq:lambda}, enlarging $K$ by that edge. Project an extension
to $E$. All cocartesian arrows of $D$ belong to $R^\otimes$, so
this projection is strong monoidal and gives the required realization.
\end{proof}

\subsection{The Gray tensor formulation}\label{sec:gray}

We explain how this construction supplies a law in the sense of
\cite[Remark 3.9 and Definition 3.32]{Kos}. Write $\Mnd$ for the one-object
$2$-category with hom the category of finite ordinals including the
empty ordinal, under ordinal sum. Write $B\W$ for the one-object
$2$-category with hom $\W$. Both are gaunt, meaning that they have
only identity invertible cells. For $\W$ this follows by applying
the order conditions to an isomorphism and its inverse, and by
additivity of word length.

Use the oplax Gray tensor of \cite[Sections~2.2--2.3]{LR}, denoted
by $\otimes_G$ on gaunt $2$-categories and by $\otimes$ on
$(\oo,2)$-categories. Label the two axes so that the source path
of the generating interchanger traverses $P$ and then $L$.
The target traverses $L$ and then $P$. In composition order the
interchanger therefore points from $LP$ to $PL$. There is a strict
functor
\[
 \Mnd\otimes_G\Mnd\longrightarrow B\W .
\]
On the two axes use the pure colours. For powers $L^r,P^s$ use
the block crossing $L^rP^s\to P^sL^r$ preserving the order in
each block. The unit and composition axioms for interchangers hold
because block crossings concatenate. Naturality for a pair of
monotone maps of ordinals holds because either composite induces
those very maps on the two colours. This verifies the directed
Gray presentation, including zero powers.

Let $J$ denote the inclusion of gaunt $2$-categories. The left
adjoint $\Str$ is strong monoidal by \cite[Corollary~2.17]{LR}.
The unit of the reflection, followed by the identification
$\Str J\simeq\id$ on the two factors, gives a comparison
\[
 J\Mnd\otimes J\Mnd\longrightarrow J(\Mnd\otimes_G\Mnd).
\]

On writing the two factors as colimits of $\Theta_2$-cells, this map
is induced by the structure maps of the two cell diagrams and the
agreement of the tensors on cells
\cite[Construction~2.14 and Theorems~2.15--2.16]{LR}.
In particular, the point and the walking arrow show that it preserves
the axes and the elementary interchanger.

Delooping Theorem~\ref{thm:coherence} gives the last map in
\[
 J\Mnd\otimes J\Mnd\longrightarrow J(\Mnd\otimes_G\Mnd)
 \longrightarrow J(B\W)\longrightarrow \mathsf{CAT}_{\oo}.
\]
Here $\mathsf{CAT}_{\oo}$ allows categories in our auxiliary
universe, so $\B$ is one of its objects. Let $X_\bullet$ be the
category-valued Segal
diagram of $\mathsf{CAT}_{\oo}$. Fixing all vertices at $\B$ gives the pullback
\[
 X_{\B,\bullet} =
 X_\bullet\times_{\operatorname{cosk}_0(X_0)}
                 \operatorname{cosk}_0(\{\B\}).
\]
Its $n$th term is equivalent to $\End(\B)^n$ by the Segal
condition \cite[Definitions~8.6--8.7 and Remark~8.8]{Haug}.
Straightening \eqref{eq:monfun} gives a map of Segal diagrams
with terms $(N\W)^n\to\End(\B)^n$. We list strings in composition
order, so the adjacent pair $(F,G)$ has composite $F\circ G$.
Precomposing both diagrams with the order reversal of
$\Delta^\op$ puts them in chronological order. The target is
then $X_{\B,\bullet}$. Composing with its projection to $X_\bullet$
gives the required functor, without any completeness assumption
on the intermediate diagram. On either axis we recover the given
coherent monad \cite[Corollary~8.9]{Haug}.

Kositsyn describes the endomorphisms in a one-object model by
strings and constructs a monad on the ordered composite
\cite[Proposition~3.31 and Remarks~3.33--3.34]{Kos}. For the law
just constructed, the composite can be computed entirely in $\W$.
The map induced by $t^{\mathrm{act}}$ in \cite[Remark~3.33]{Kos}
takes the generator to a path using each axis once. We can check
the order intrinsically after comparison with $J(B\W)$. There is
no multiplication $(LP)^2\to LP$ in $\W$, since the middle $P$
precedes the second $L$. Hence the image is $PL$, traversing $L$
and then $P$. The resulting map $J\Mnd\to J(B\W)$ is determined
by this word. Both ends are nerves of gaunt $2$-categories and
there is a unique arrow $(PL)^n\to PL$ in $\W$ for each $n$.
These arrows are the operations we use below.

\section{The composite as a monad}\label{sec:composite}

The word $PL$ is a monoid in $\W$. Its $n$-ary operation folds each
colour into its single output slot. This is an arrow of $\W$
because the output $P$ precedes the output $L$. The maps for all
arities compose by substitution, as both sides preserve the colour
of every position and there is just one output of each colour.
The nullary operation inserts both units. For the binary operation,
sorting the word $PLPL$ gives \eqref{eq:mult}. Denote by $M$ the
monad of the free logos adjunction \eqref{eq:freelog}. We use the
identification of free objects in $\Log$ to transport its structure
to $PL$, with unit $k=yL\circ i$. We now have two coherent
multiplications on this functor.

\begin{proposition}\label{prop:monad}
The realization of the monoid $PL$ of $\W$ is equivalent to $M$ as
a monad. The canonical morphisms from $L$ and $P$ are given by
\[
 d_L=yL:L\longrightarrow M,\qquad d_P=P i:P\longrightarrow M.
\]
Under the identification with $PL$ the two products satisfy
\begin{equation}\label{eq:factor}
 \mu^M(d_P*d_L)\simeq\id_{PL},\qquad
 \mu^M(d_L*d_P)\simeq\lambda.
\end{equation}
Here $*$ is horizontal composition.
\end{proposition}

\begin{proof}
The counit of the free logos adjunction makes each component of
$\mu^M:PLPL\to PL$ geometric. We show that $\mu^M$ is admissible
over the fold, so that the same lifting argument will compare the
two multiplications in all arities.

Seven of the sixteen subsets omit a whole $PL$-block. In these cases the
insertion of that block is $k$. The unit laws reduce the composite
with $\mu^M$ to the insertion of the remaining subword into $PL$,
including $k$ itself if both blocks were omitted. The induced map
on the image is the identity.

In the other nine cases both blocks contribute. Denote the insertion in the
second block by $h:E_b\to PL$. At $C$ the insertion of the
whole subword into $PLPL$ has the following three forms.
\[
\begin{array}{c|l|l}
 \text{first block}&\text{insertion at }C&
                       \text{property}\\ \hline
 PL & PL(h_C)&\text{geometric}\\
 P  & P(i_{PLC}\circ h_C)&\text{cocontinuous}\\
 L  & y_{LPLC}\circ L(h_C)&\text{lex}
\end{array}
\]
These identities follow from horizontal composition of the two
insertions. In the last row Yoneda is applied to the finitely
complete category $LPLC$. In each case postcomposition with
$\mu^M_C$ preserves the required property. This proves the test
whenever both colours occur, for then the image is the entire target.

The remaining two cases are $PP$ and $LL$. We factor their restrictions through their single
output colours. Write $\eta^P=y$, $\eta^L=i$ and $\mu^P=m$, $\mu^L=\ell$.
For either letter $A$, we have $d_A\eta^A\simeq k$. The two maps
\[
 \mu^M(d_A*d_A),\quad d_A\mu^A : AA\longrightarrow PL
\]
have the same restriction along $\eta^A A$. Indeed,
\[
 \mu^M(d_A*d_A)(\eta^A A)
 \simeq\mu^M(k*d_A)
 \simeq\mu^M(kM)d_A
 \simeq d_A ,
\]
and the other restriction is $d_A$ by the unit law of $A$.
Both maps are lex for $A=L$ and cocontinuous for $A=P$, by the
table and the definition of $d_A$. The parametrized free adjunction
identifies them. This gives the required factorization through $d_A$
with induced map $\mu^A$.

Pull the trivial fibration $\pi$ of Theorem~\ref{thm:coherence} back
along the operator map of the walking monoid that sends its generator
to $PL$ and its operations to the folds. Normalize $M$ on the powers
of $PL$ via \eqref{eq:freelog}. The base is now the one-colour
operator category, with its tensor transports fixed.
By Lemma~\ref{lem:subst}, admissibility
of the unit and multiplication gives a section on the entire normalized
diagram. Realizing the formal monoid gives a second section. Applying
\eqref{eq:relative} with $q=1$ to these two sections at the endpoints,
relative to their common tensor transports, gives an equivalence
in all arities inducing the identity on $PL$.

The inclusions of the two letters into $PL$ are monoid maps in
$\W$ and realize the indicated unit insertions. The two products
in \eqref{eq:factor} are the identity and the crossing on positions.
We identify the induced algebra restrictions after
Theorem~\ref{thm:EM}.
\end{proof}

\section{Rigidity of the crossing}\label{sec:unique}

The two comparisons involving $L$ force the crossing to be lex.
We need a criterion for an adjoint that uses only the unit and
associativity equivalences.

\begin{lemma}\label{lem:rigid}
Let $A$ be any category and suppose $b:LA\to A$ satisfies
$b i_A\simeq\id$ and $b Lb\simeq b\ell_A$. Then $i_A\dashv b$.
Consequently $A$ has finite limits and $b$ is lex.
\end{lemma}

\begin{proof}
We adapt the dual of the argument in
\cite[Lemma~1.4 and Propositions~4.4 and~4.6]{AB} to finite-limit
completion, without assuming a coherent algebra structure on $b$.
For every finitely complete $D$ one has $i_D\dashv a_D$.
Indeed, applying $a_D$ and using $a_Di_D\simeq\id$ gives a natural
map $\Map_{LD}(i_D d,u)\to\Map_D(d,a_Du)$. It is an equivalence
on generators by full faithfulness, and both sides preserve finite
limits in $u$. Hence it is an equivalence on $LD$. In particular
$i_{LA}\dashv\ell_A$. Form the mate
\[
 \theta:i_{LA}\longrightarrow L i_A
\]
of the unit-law equivalence $\id_{LA}\simeq\ell_A L i_A$.
Then $\ell_A\theta$ is an equivalence since $i_{LA}$ is fully
faithful. Also $\theta i_A$ is an equivalence, since both endpoints
lie in the image of $i_{LA}$ by naturality of $i$, and $\ell_A$
is inverse on that image. Consider
\[
 v:i_A b\simeq Lb\,i_{LA}\xrightarrow{Lb\,\theta} Lb\,L i_A
      \simeq\id_{LA}.
\]
Here $\theta$ and $v$ are transformations between functors of
$\infty$-categories. We need invertibility only after certain
restrictions.
Since $\theta i_A$ is invertible, so is $v i_A$. Also $b v$ is invertible. Indeed, naturality of
$b Lb\simeq b\ell_A$ identifies the middle arrow of $b v$ with
$b\ell_A\theta$ up to equivalences of its endpoints.

Applying $b$ gives a map
$\Map_{LA}(i_A d,u)\to\Map_A(b i_A d,b u)$.
A map back sends $g$ to $v_u\,i_A(g)\,v_{i_A d}^{-1}$.
The composite on the first space is homotopic to the identity
by naturality of $v$. On the second it is an equivalence, since $b i_A$
is equivalent to the identity and $b v$ is invertible. Thus
application of $b$ is an equivalence of mapping spaces, naturally
in $d,u$, giving the adjunction. For a finite diagram $H$ in $A$,
the object $b(\lim i_A H)$ is a limit of $H$. Indeed, mapping
$d$ into it gives $\lim\Map_{LA}(i_A d,i_A H)\simeq\lim\Map_A(d,H)$.
Now $b$ preserves finite limits as a right adjoint.
\end{proof}

\begin{proposition}[A test on one monad]\label{prop:force}
Let $F:\B\to\B$ be any endofunctor. Consider transformations
$\delta:LF\to FL$ equipped with an equivalence $\delta\,iF\simeq F i$
and satisfying
\begin{equation}\label{eq:onetest}
          \delta\,\ell F\simeq F\ell\,\delta L\,L\delta .
\end{equation}
We require the existence of the latter equivalence and do not
include a choice of it in the data. The space of these pairs is
contractible if $F$ carries finitely complete categories and lex
functors between them to the same kinds of objects and maps.
Otherwise it is empty. Every such $\delta$ has lex components.
\end{proposition}

\begin{proof}
Given $\delta$ and a finitely complete $A$, put
$b_A=F a_A\,\delta_A:LFA\to FA$. The unit comparison gives
$b_A i_{FA}\simeq\id$. By \eqref{eq:onetest}, the algebra equation
for $a_A$ and naturality of $\delta$ we have
\[
\begin{aligned}
 b_A\ell_{FA}
 &\simeq F(a_A\ell_A)\,\delta_{LA}\,L\delta_A\\
 &\simeq F(a_A L a_A)\,\delta_{LA}\,L\delta_A\\
 &\simeq F a_A\,\delta_A\,L(Fa_A)\,L\delta_A=b_A L b_A .
\end{aligned}
\]
Lemma~\ref{lem:rigid} gives finite limits in $FA$ and identifies
$b_A$ with their evaluation. For a lex $f:A\to A'$ we have
$f a_A\simeq a_{A'}L f$ by free extension. Hence
$Ff\, b_A\simeq b_{A'} L(Ff)$. Apply this equivalence to a limiting
cone on the image under $i_{FA}$ of a finite diagram. It says that
$Ff$ preserves its limit in $FA$. Finally, for arbitrary $C$,
\[
 b_{LC}\,L(F i_C)\simeq F(\ell_C\,L i_C)\,\delta_C\simeq\delta_C ,
\]
so $\delta_C$ is lex as well.

Conversely, if $F$ has the stated preservation property, $FL$ takes
values functorially in $\Lex$. The free adjunction on diagrams
gives a contractible space of lex extensions of $F i$ along $iF$,
including their restriction equivalences. Each satisfies
\eqref{eq:onetest}. Indeed both sides are lex, since $F\ell$ is
lex, and along $iLF$ they reduce to $\delta$ and
$F\ell\,F iL\,\delta\simeq\delta$. Thus the space of extensions
is exactly the space in the statement.
\end{proof}

The qualification about \eqref{eq:onetest} matters. Take $F$
constant at the category $E$ of finite $\mathbb Z/2$-sets and
$\delta$ constant at $a_E$. The nonidentity group element acts
naturally on every object of $E$. Postcomposing a comparison
$a_E\ell_E\simeq a_E L a_E$ with this automorphism gives a second
one. Restrict along $i_{LE}i_E$ and evaluate on the free orbit.
The two maps differ by a nontrivial permutation, so the two
comparisons lie in different components of the fibre over the
given pair. Since the space of pairs is contractible, the fibre
is equivalent to the total space. Choosing a multiplication
comparison without imposing coherence can therefore destroy
contractibility.

For $F=P$, Corollary~\ref{cor:lift} supplies the required
preservation. Once the two comparisons for $L$ hold, the crossing
is therefore equivalent to \eqref{eq:lambda} with its specified
restriction. We next include the choices of all comparisons and
their higher homotopies.

\begin{theorem}[Uniqueness with fixed monads]\label{thm:unique}
The homotopy fibre of
\[
 \mathcal F(\W)\longrightarrow\mathcal F(\W_L)\times\mathcal F(\W_P)
\]
over the pair of associative algebras $(L,P)$ is contractible.
\end{theorem}

\begin{proof}
We first fix tensor transports, retaining the identifications of
both monads. Consider the restriction square
\[
\begin{tikzcd}[column sep=large]
 X=\mathcal F(\W) \arrow[r] \arrow[d] &
 Y=\mathcal F(\W_L)\times\mathcal F(\W_P) \arrow[d] \\
 \mathcal F(R) \arrow[r] & \mathcal F(R_L)\times\mathcal F(R_P).
\end{tikzcd}
\]
The bottom arrow is an equivalence by freeness. Take the fibres
$X_0,Y_0$ of the vertical maps at $r$ and its restriction. Then
$X_0\simeq X\times_Y Y_0$. Choose $y_0\in Y_0$ given by the two
normalized monads of Theorem~\ref{thm:coherence}. The fibre in the
statement is thus the homotopy fibre of $X_0\to Y_0$ at $y_0$.

By \eqref{eq:resfib} the vertical fibres and the fibre of
$X_0\to Y_0$ can be computed strictly. For the latter,
put $K=R^\otimes\cup D_L\cup D_P$. Restriction from $D$ to $K$
is a Kan fibration on cores. Fixing $r$ on $R^\otimes$ gives
$X_0\to Y_0$ by pullback, since the two pure diagrams agree on
their intersection. Indeed $D_L\cap D_P$ consists of operators
between tuples of empty words and lies in $R^\otimes$. Every
cocartesian edge is already fixed.
It remains to compute the space of extensions of the prescribed
diagram on $K$.

Consider any such extension. Its crossing satisfies the four
comparisons by the relations in $\W$. Proposition~\ref{prop:force}
gives the test on the full subset, and the unit comparisons give
the tests on the proper subsets. Thus the crossing is admissible.
By Lemmas~\ref{lem:walking} and~\ref{lem:subst} every word map is
admissible. Factoring each operator into tensor transport and vertical
block maps gives the assertion for all edges of $D$.

For a family of extensions parametrized by $\Delta^q$, every edge
in the parameter direction at a fixed object is constant, since
$K$ contains all vertices. Each mixed edge of $D\times\Delta^q$
is homotopic to the composite of such an identity and an edge of
one of the extensions at a vertex. Hence the whole family, paired
with the projection to $D$, factors through $\A^\otimes$.
Conversely every relative section of $\pi$ gives such a family.
Its parameter edges are identities at each object, hence equivalences
in the functor category, so the family belongs to the core.
The fibre is therefore the space of sections relative to $K$,
contractible by \eqref{eq:relative}.
\end{proof}

The comparison in Section~\ref{sec:gray} gives existence in the Gray
tensor formulation. Identifying the space of all Gray tensor laws
with the fibre in Theorem~\ref{thm:unique} would require a further
comparison.

\section{Descent and the algebras}\label{sec:alg}

A category $C$ with finite limits and small colimits has separate
evaluation maps $a_C$ and $e_C$. The two orders of evaluation on
$LPC$ give the mixed equation for a composite action. We first
show exactly what that equation detects. We then identify the
space of coherent actions.

\begin{proposition}\label{prop:detector}
Suppose $C$ has finite limits and small colimits. The following
conditions are equivalent.
\begin{enumerate}
\item $C$ satisfies descent for small colimits.
\item The colimit evaluation $e_C:PC\to C$ is lex.
\item There is an equivalence of functors $LPC\to C$
\begin{equation}\label{eq:mixed}
 a_C\,L e_C\simeq e_C\, P a_C\,\lambda_C.
\end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
The first condition implies the second by extending $\id_C$ in
\eqref{eq:geom}. For the converse take $X:K\to C$ with colimit
$X_*$. Put $W=\colim_k y_C X_k$, with its comparison to $y_C X_*$.
The map $W\to y_C X_*$ becomes an equivalence under $e_C$, since
it evaluates to the comparison from $\colim_k X_k$ to the given
colimit $X_*$. We check the two implications of
Lemma~\ref{lem:descent}.

If $Y\to X$ is cartesian on $K$, then $y_CY\to y_CX$ is cartesian
there. Take the two colimits in $PC$. By descent in $PC$ the
resulting map of cocones is cartesian. Applying the lex and
cocontinuous $e_C$ shows that taking colimits of $Y$ and $X$ in
$C$ gives cartesian squares at the vertices.

For the other direction take $Z\to X_*$ in $C$. By stability in $PC$
there is a canonical equivalence
\[
 \colim_k(y_C X_k\times_{y_C X_*}y_C Z)
       \simeq W\times_{y_C X_*}y_C Z .
\]
Indeed, pull the colimit with vertex $W$ back along the projection
from the right side to $W$. Applying $e_C$ and using the equivalence
just proved identifies the canonical map
$\colim_k(X_k\times_{X_*}Z)\to Z$ as an equivalence. This argument uses no preservation of colimits by $y_C$.

To relate exactness to the mixed equation, observe that for every finitely complete $A$,
\begin{equation}\label{eq:lift}
 P a_A\,\lambda_A\simeq a_{PA}.
\end{equation}
Indeed, the left side is lex and restricts to $P(a_A i_A)$ along
$i_{PA}$, hence to $\id_{PA}$. This identifies it with $a_{PA}$
by \eqref{eq:free}. If $e_C$
is lex, its compatibility with $a$ gives \eqref{eq:mixed}. Conversely,
for any finite diagram $D$ in $PC$ form the limit of $i_{PC}D$
in $LPC$. The right side of \eqref{eq:mixed} sends its limiting
cone to the image under $e_C$ of the limiting cone on $D$, by
\eqref{eq:lift}. The left side sends it to a limiting cone on
$e_CD$. Naturality identifies the entire cones, so $e_C$ is lex.

For this implication existence of an equivalence suffices. Once
$e_C$ is lex, both sides of \eqref{eq:mixed} are lex and restrict
to $e_C$ along $i_{PC}$. Comparisons inducing the identity there
form a contractible space by \eqref{eq:free}.
\end{proof}

Since $y_C$ preserves the terminal object and $e_C y_C\simeq\id$,
only pullbacks need testing. This gives a short proof of the section
case of \cite[Lemma~6.2]{First}.

\begin{corollary}\label{cor:splitdesc}
Let $q:E\to C$ preserve finite limits and small colimits, where
$E$ is a logos and $C$ has both kinds of operations. If $q$ admits
a section $s$ in $\B$, then $C$ is a logos.
\end{corollary}

\begin{proof}
By the free colimit property,
\[
 e_C\,Pq\simeq q\,e_E.
\]
Both sides are cocontinuous extensions of $q$. The right side is
lex by Proposition~\ref{prop:detector}. To check $e_C$ on a finite
diagram of $PC$, lift the diagram by $Ps$ and take its limit in
$PE$. The functor $Pq$ carries this to a limit of the original
diagram since $Pq$ is lex and $Pq\,Ps\simeq\id$. The composite
$e_C Pq$ carries that same limit to a limit. This proves exactness
of $e_C$, giving descent by Proposition~\ref{prop:detector}.
The section is used only on the diagram.
\end{proof}

\subsection{Identifying the monads}

We recall the transport result needed for the monadicity argument.
Here $K$ denotes a fixed small diagram shape.

\begin{lemma}\label{lem:split}
Suppose $X_\bullet$ is a simplicial diagram in which each category
admits $K$-colimits and every transition functor preserves them.
Given a split augmentation in $\B$ to $C$, the category $C$ admits
$K$-colimits and $q:X_0\to C$ preserves them. The dual statement
holds for limits.
\end{lemma}

\begin{proof}
We recall the comparison of \cite[Lemma~6.1]{First}. Number the faces
so the extra degeneracies $s:C\to X_0$, $t:X_0\to X_1$ satisfy
\[
 \delta:qs\simeq\id,\qquad d_0t\simeq\id,\qquad
 d_1t\simeq sq,\qquad qd_0\simeq qd_1 .
\]
For a colimit cocone $a$ on $H:K\to X_0$, compare a colimit cocone
$b$ on $tH$ with $ta$ by $\theta:b\to ta$. Since $d_0$ preserves
colimits of this shape, $d_0\theta$ is invertible. Hence
$q d_1\theta$ is invertible. Thus $v=d_1\theta:d_1b\to sqa$ is a
map of cocones on $sqH$ with initial source and $qv$ invertible.

For any cocone $c$ on $qH$, the space of maps $qa\to c$ over $qH$
is a homotopy retract of the contractible space of maps $d_1b\to sc$
over $sqH$. The two maps are
\[
 f\longmapsto s(f)v,\qquad
 g\longmapsto \delta_c\,q(g)\,(qv)^{-1}\delta_{qa}^{-1},
\]
where we identify the base diagrams along $\delta_{qH}$. Their
composite is homotopic to the identity by naturality of $\delta$.
Thus $qa$ is initial. Every diagram in $C$ lifts along $s$, which
also proves existence. Pass to opposites for limits.
\end{proof}

\begin{theorem}\label{thm:EM}
The forgetful functors from $\Lex,\Coc,\Log$ to $\B$ and the
functor $V:\Log\to\Lex$ are monadic. There are equivalences
over $\B$
\[
 \Alg_L(\B)\simeq\Lex,\quad
 \Alg_P(\B)\simeq\Coc,\quad
 \Alg_{PL}(\B)\simeq\Log\simeq\Alg_{\barP}(\Lex).
\]
\end{theorem}

\begin{proof}
Monadicity is \cite[Theorem~1.2]{First}. We recall how the descent
test above enters the argument. The free functors are given by
\eqref{eq:free}, \eqref{eq:freelog} and \eqref{eq:geom}, and the
forgetful functors reflect equivalences. For a simplicial diagram
split after forgetting to $\B$, Lemma~\ref{lem:split} gives the
operations on the augmentation object $C$, preserved by $q:X_0\to C$.
For logoi the section of $q$ gives descent by
Corollary~\ref{cor:splitdesc}.

Each other augmentation leg factors through face maps and $q$,
so it too preserves the operations. The higher simplices of the
augmentation are retained since the subcategories contain all
simplices with the specified vertices and edges. No extra degeneracy
need preserve the operations.

The split realization is absolute \cite[Section~4.7.2]{HA}.
A functor $h:C\to D$ preserves the required operations exactly
when $hq$ does, as one sees by lifting a diagram along the section
and applying $q$ to its universal cone. Thus the equivalence
\[
 \Map_\B(C,D)\simeq\lim_{[n]\in\Delta}\Map_\B(X_n,D)
\]
restricts to the structure-preserving components. On the right these
are detected at degree zero by the face maps. This verifies the
split realization condition of \cite[Theorem~4.7.3.5]{HA}.
For $V$, a splitting in $\Lex$ gives one in $\B$, and this argument
computes the same realization in $\Log$ and $\Lex$.

Proposition~\ref{prop:monad} identifies the monad of $\Log\to\B$.
Let $H:\Lex\to\Log$, $H(A)=PA$, be left adjoint to $V$. The underlying
functor $U:\Log\to\B$ factors through $\Coc$, so it has a coherent
$P$-action, obtained from the free cocompletion adjunction, with
components $e_E$. The subcategory $\Fun(\Log,\Lex)$ of
$\Fun(\Log,\B)$ is acted on by the monoidal subcategory of
Corollary~\ref{cor:lift}. The action map $P U\to U$ has lex
components by Proposition~\ref{prop:detector}. Up to homotopy these
components, the monad operations and identities generate all module
operations. Every simplex on such edges is retained, giving a
coherent $\barP$-action on $V$. The comparison
\[
 \barP A\xrightarrow{\barP(y_A)}\barP V H A
 \xrightarrow{e_{PA}}V H A
\]
is $m_A P y_A\simeq\id_{PA}$ on underlying categories.
By the endomorphism-monad criterion
\cite[Proposition 4.7.3.3(2)]{HA}, this action exhibits $\barP$
as the adjunction monad.
\end{proof}

\subsection{The space of actions and the comparison maps}

Let $S_T(C)$ be the homotopy fibre of
$\Alg_T(\B)^\simeq\to\B^\simeq$ at $C$. For $T=PL$ this map is
the inclusion of the components of logoi by Theorem~\ref{thm:EM},
since every equivalence between logoi is geometric. Thus $S_{PL}(C)$
is contractible for a logos and empty otherwise.

Similarly, $S_L(C)$ and $S_P(C)$ are contractible whenever the
corresponding operations exist. For a logos, the homotopy fibre of
\[
 S_{PL}(C)\longrightarrow S_L(C)\times S_P(C)
\]
over the two canonical \emph{coherent} actions is contractible.
Here the identifications are in the algebra categories over $C$.
Specifying arbitrary equivalences of the underlying evaluation
functors would be a different condition. For logoi $C,D$ the
mapping space between their composite algebras is
$\Fun^\geo(C,D)^\simeq$.

To identify $d_L,d_P$ with the comparisons induced by forgetting
structure, recall that $M$ is the endomorphism monad of $U$.
For $T=L,P$, the classification of actions
\cite[Corollary~4.7.1.41 and Proposition~4.7.3.3]{HA} gives, in
the homotopy category of spaces,
\[
 \Map_{\Alg(\End(\B))}(T,M)
 \simeq
 \operatorname{fib}_{U}\!\left(
 \Fun(\Log,\Alg_T(\B))^\simeq\longrightarrow\Fun(\Log,\B)^\simeq
 \right).
\]
Indeed, for fixed $T$ the section description of modules
\cite[Remark~4.2.2.19]{HA} gives an equivalence over $\Fun(\Log,\B)$
\[
 \operatorname{LMod}_T\bigl(\Fun(\Log,\B)\bigr)
 \simeq\Fun\bigl(\Log,\Alg_T(\B)\bigr).
\]
After fixing the algebra diagram of $T$, the module entries on
the left are functors $\Log\to\B$. The action is by postcomposition,
so currying gives a $\Log$-diagram of module sections, with the
conditions on inert edges detected objectwise. The same argument
with a simplex of parameters identifies the maps and higher
simplices. After pullback along the fixed algebra diagram, evaluation
of sections at $[0]$ is a Kan fibration on cores by the restriction
argument of \eqref{eq:resfib}. The inert-edge conditions select
a union of components, so the strict fibre still computes the
homotopy fibre. Taking this fibre over $U$ gives the indicated
space of lifts.
By Theorem~\ref{thm:EM} we are lifting $U$ to $\Lex$ or $\Coc$.
Forgetting the other operation gives one lift. The space of lifts is
contractible, since diagrams in either subcategory are detected on
vertices and edges, and every equivalence between them stays inside.
Thus each comparison agrees with $d_T$ as an associative algebra map.

\subsection{Which pullbacks detect descent?}

A cospan in $PC$ has three positions. We can require two of them
to be representable, provided we allow the remaining position to
vary. The distinction between the two possible tests is the
distinction between stability under base change and descent.

\begin{proposition}\label{prop:two}
Let $C$ have finite limits and small colimits. Consider the following
tests for preservation of pullbacks by $e_C$, with $a,b\in C$ and
$W\in PC$ arbitrary.
\[
\begin{array}{ll}
 \mathrm{(I)} & W\longrightarrow y_Ca\longleftarrow y_C b,\\[2pt]
 \mathrm{(II)}& y_Ca\longrightarrow W\longleftarrow y_C b .
\end{array}
\]
Test \textup{(I)} holds if and only if small colimits in $C$ are
stable under base change. In that case $e_C$ preserves all pullbacks
over representables. Tests \textup{(I)} and \textup{(II)} together
are equivalent to descent.
\end{proposition}

\begin{proof}
For any $W$, the slice $(PC)_{/W}$ is generated under small
colimits by arrows with representable source. Indeed, consider
the objects $X$ for which every map $X\to W$ belongs to this
closure. They include the representables and are closed under small
colimits, since a map out of a colimit restricts to a compatible
family and the slice computes colimits on the sources.

Suppose \textup{(I)} holds. In the proof of
Proposition~\ref{prop:detector} the comparison for base change
along $Z\to X_*$ used only the pullback of
\[
        \colim_k y_C X_k\longrightarrow y_C X_*
                                    \longleftarrow y_C Z .
\]
This gives $\colim_k(X_k\times_{X_*}Z)\simeq Z$ even for the
empty diagram. For a diagram over $A$ and a map $B\to A$, take
$Z=X_*\times_A B$. Thus every small colimit in $C$ is stable
under base change.
Conversely, under this stability hypothesis, both sides of
\[
 e_C(X\times_W Y)\longrightarrow e_C X\times_{e_C W}e_C Y
\]
preserve small colimits separately in $X,Y$ over $W$. On the left
use stability in $PC$ and cocontinuity of $e_C$. On the right use
stability in $C$. The slice generation just proved reduces the
comparison to pairs of representable sources. If $W$ is itself
representable, the reduced comparison is invertible by full
faithfulness and left exactness of $y_C$ and $e_Cy_C\simeq\id$.
This gives the assertion about representable bases, including
\textup{(I)}. For general $W$ the reduced comparison is exactly
\textup{(II)}. Now apply Proposition~\ref{prop:detector}, since
$e_C$ always preserves the terminal object.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Corollary~\ref{cor:lift} and Theorem~\ref{thm:coherence} give the lift
and law. Theorem~\ref{thm:unique} proves uniqueness and
Proposition~\ref{prop:reverse} excludes the reverse law.
Proposition~\ref{prop:monad} gives the composite, and
Theorem~\ref{thm:EM} and Proposition~\ref{prop:detector} give the
algebras and the mixed equation. Proposition~\ref{prop:two}
reduces the pullback test to the stated cospans. For a logos $C$ the action itself
is
\[
 PLC\xrightarrow{P a_C}PC\xrightarrow{e_C} C .
\]
It is geometric and restricts along $y_{LC}i_C$ to $\id_C$, hence
is the free logos counit. Its restrictions along $d_L$ and $d_P$
are $a_C$ and $e_C$. Thus the equivalence of algebra categories
also identifies the two forgetful functors to $\Lex$ and $\Coc$.
\end{proof}

\subsection{A pullback over a colimit}

Let $C=\Spc_{\U,\le n}$ be the category of small $n$-types, $n\ge0$.
For a nonzero small abelian group $A$ put $S=K(A,n+1)$.
The presheaf $F=\colim_S y_C(*)$ is constant at $S$.
Take both maps $y_C(*)\to F$ at the same base point. Their
pullback is constant at $\Omega S$ by Proposition~\ref{prop:large}.
Since $e_C$ sends the constant presheaf at any small space $T$
to $\colim_T *\simeq\tau_{\le n}T$, we get
\[
\begin{tikzcd}[column sep=large]
 e_C\bigl(y_C(*)\times_F y_C(*)\bigr) \arrow[r] \arrow[d,"\simeq"'] &
 e_C y_C(*)\times_{e_C F}e_C y_C(*) \arrow[d,"\simeq"]\\
 \tau_{\le n}\Omega S \arrow[r] & \Omega\tau_{\le n}S .
\end{tikzcd}
\]
The lower map $K(A,n)\to *$ collapses the loop space detected by the
pullback. Both separate actions exist, but \eqref{eq:mixed} fails.

For $n=0$ we have $C=\mathsf{Set}_{\U}$. Base change reindexes
families of sets and preserves pointwise colimits. This includes
higher indexing categories since diagrams of sets factor through
the homotopy category. Thus $e_C$ preserves all pullbacks over
representable bases by Proposition~\ref{prop:two}, yet fails
test \textup{(II)}. Taking $S=BG$ for any nontrivial small
group recovers $G\to *$ from the introduction.

\subsection{Descent with large mapping spaces}

Let $D$ be the ordinary category with two objects $d_0,d_1$ whose
only nonidentity arrows form a set of cardinality $\kappa$ from
$d_0$ to $d_1$. Put $E=PLD$ and $x_i=y_{LD}i_D(d_i)$. Both units are fully faithful, so
$\Map_E(x_0,x_1)\simeq\Map_D(d_0,d_1)$. No small full
subcategory of the logos $E$ contains both generators.
Choose distinct arrows $\alpha,\beta$
from $d_0$ to $d_1$. They define a functor from the finite cospan
shape to $LD$, although no small full subcategory of $LD$ contains
its image. By Proposition~\ref{prop:large} the pullback of the
corresponding maps $x_0\to x_1$ is represented by
\[
 z=i_Dd_0\times_{i_Dd_1}i_Dd_0
\]
with legs induced by $\alpha$ and $\beta$. The restriction of
$y_{LD}z$ along $i_D$ is the empty presheaf on $D$. Indeed, at
$d_0$ one takes the pullback of two distinct points of a discrete
space, and $\Map_{LD}(i_Dd_1,i_Dd_0)$ is empty. Yet $y_{LD}z$
has a point at $z$, given by the identity. Thus restricting to
the original generators would miss a noninitial pullback.

Now take $C=E\times\mathsf{Set}_{\U}$. The objects $(x_i,*)$ have
the same large mapping space between them. The category $C$ still
has finite limits and small colimits, computed in each factor.
Let $G$ be a nontrivial small group and consider the constant
$BG$-diagram at $(0_E,*)$, where $0_E$ is initial in $E$. Its
colimit is $(0_E,*)$, since $BG$ is connected and the second
factor takes colimits in sets. Descent for the empty diagram in
$E$ gives $E_{/0_E}\simeq\one$. Thus the comparison
\eqref{eq:descent} for this diagram identifies with
\[
 \mathsf{Set}_{\U}\longrightarrow
 \Fun\bigl((BG)^\op,\mathsf{Set}_{\U}\bigr).
\]
It gives every set the trivial action and misses the regular
right $G$-set. By Proposition~\ref{prop:detector}, $e_C$ fails
to preserve pullbacks. Thus $E$ admits a composite action and
$C$ does not, although both contain the same full copy of $D$.


\newpage
\begin{thebibliography}{Sun26b}
\small
\setlength{\itemsep}{3.5pt plus 1pt}
\setlength{\parsep}{0pt}
\setlength{\parskip}{0pt}
\raggedright

\bibitem[AB26]{AB}
F.~Abell\'an and T.~Blom, \emph{Lax-idempotent monads in homotopy
theory}, preprint, 2026.
\href{https://arxiv.org/abs/2610.41904}{arXiv:2610.41904}.

\bibitem[Ane19]{Anel}
M.~Anel, \emph{Descent \& Univalence}, HoTTEST seminar, 2 May 2019.
\href{https://www.math.uwo.ca/faculty/kapulkin/seminars/hottestfiles/Anel-2019-05-2-HoTTEST.pdf}{Lecture slides}.

\bibitem[Bec69]{Beck}
J.~Beck, \href{https://doi.org/10.1007/BFb0083084}{\emph{Distributive laws}}, in
\emph{Seminar on Triples and Categorical Homology Theory},
Lecture Notes in Mathematics \textbf{80}, Springer, 1969, 119--140.

\bibitem[GL12]{GL}
R.~Garner and S.~Lack, \emph{Lex colimits}, J. Pure Appl. Algebra
\textbf{216} (2012), 1372--1396.
\href{https://arxiv.org/abs/1107.0778v2}{arXiv:1107.0778v2}.

\bibitem[GH15]{GH}
D.~Gepner and R.~Haugseng, \emph{Enriched $\infty$-categories via
non-symmetric $\infty$-operads}, Adv. Math. \textbf{279} (2015), 575--716.
\href{https://arxiv.org/abs/1312.3178v4}{arXiv:1312.3178v4}.

\bibitem[Hau21]{Haug}
R.~Haugseng, \emph{On lax transformations, adjunctions, and monads
in $(\infty,2)$-categories}, Higher Structures \textbf{5} (2021), 244--281.
\href{https://doi.org/10.21136/HS.2021.07}{doi:10.21136/HS.2021.07}.

\bibitem[Joy24]{Joyal}
A.~Joyal, \emph{A research program for higher $\mathcal V$-topoi},
joint work with M.~Anel, in \emph{Homotopical Algebra and Higher Structures},
\href{https://doi.org/10.4171/OWR/2024/39}{Oberwolfach Report 39/2024},
2290--2291.

\bibitem[JT07]{JT}
A.~Joyal and M.~Tierney, \emph{Quasi-categories vs Segal spaces},
in \emph{Categories in Algebra, Geometry and Mathematical Physics},
Contemp. Math. \textbf{431} (2007), 277--326.
\href{https://arxiv.org/abs/math/0607820}{arXiv:math/0607820}.

\bibitem[Kos21]{Kos}
R.~Kositsyn, \emph{Factorization systems in $\infty$-categories},
preprint, 2021.
\href{https://arxiv.org/abs/2105.14654v2}{arXiv:2105.14654v2}.

\bibitem[LR25]{LR}
F.~Loubaton and J.~Ruit, \emph{On the squares functor and the
Gaitsgory--Rozenblyum conjectures}, preprint, 2025.
\href{https://arxiv.org/abs/2507.07807v2}{arXiv:2507.07807v2}.

\bibitem[Lur09]{HTT}
J.~Lurie, \emph{Higher Topos Theory}, Annals of Mathematics Studies
\textbf{170}, Princeton University Press, 2009.
\href{https://people.math.harvard.edu/~lurie/papers/highertopoi.pdf}{Online edition}.

\bibitem[Lur17]{HA}
J.~Lurie, \emph{Higher Algebra}, 18 September 2017.
\href{https://people.math.harvard.edu/~lurie/papers/HA.pdf}{Online manuscript}.

\bibitem[Mar99]{Marm99}
F.~Marmolejo, \emph{Distributive laws for pseudomonads},
Theory Appl. Categ. \textbf{5} (1999), 91--147.

\bibitem[Mar04]{Marm}
F.~Marmolejo, \href{https://doi.org/10.1016/j.jpaa.2004.04.008}
{\emph{Distributive laws for pseudomonads II}},
J. Pure Appl. Algebra \textbf{194} (2004), 169--182.

\bibitem[MW12]{MW}
F.~Marmolejo and R.~J.~Wood,
\emph{Kan extensions and lax idempotent pseudomonads},
Theory Appl. Categ. \textbf{26} (2012), 1--29.
\href{https://tac.mta.ca/tac/volumes/26/1/26-01.pdf}{Full text}.

\bibitem[Mar26]{Mar}
Y.~Maruyama, \emph{Higher duality theory. Geometric HoTT and classifying
$\oo$-toposes}, preprint, 2026.
\href{https://arxiv.org/abs/2611.29830v1}{arXiv:2611.29830v1}.

\bibitem[Nik19]{Nikolic}
B.~Nikoli\'c, \emph{Strictification tensor product of $2$-categories},
Theory Appl. Categ. \textbf{34} (2019), 635--661.
\href{https://arxiv.org/abs/1810.12213v1}{arXiv:1810.12213v1}.

\bibitem[Sun26a]{First}
Z.~Sun, \emph{Higher Theories and the Algebra of Logoi},
Zenodo preprint, v1, 2026.
\href{https://doi.org/10.5281/zenodo.25554215}{doi:10.5281/zenodo.25554215}.

\bibitem[Sun26b]{Second}
Z.~Sun, \emph{A Syntax for Higher Geometric Theories},
Zenodo preprint, v1, 2026.
\href{https://doi.org/10.5281/zenodo.25577661}{doi:10.5281/zenodo.25577661}.

\bibitem[Wal19]{Walker}
C.~Walker, \emph{Distributive laws via admissibility},
Appl. Categ. Structures \textbf{27} (2019), 567--617.
\href{https://arxiv.org/abs/1706.09575v2}{arXiv:1706.09575v2}.

\end{thebibliography}
\end{document}